\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,listings}
\usepackage[margin=1.12in]{geometry}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{thm}{Theorem}
\newcommand{\res}{\operatorname{res}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cy}{\operatorname{cyc}}
\newcommand{\C}{\mathbb C}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dep}{\operatorname{dep}}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\begin{document}
\title[Two bounds for the Nagata--Higman index]{Two bounds for the Nagata--Higman index\\ by Plancherel and local alternation}
\DeclareRobustCommand{\authorline}{\mbox{EntropyOutOfEntropy}\\[3pt]\mbox{\small\ttfamily maradona20200204@gmail.com}}
\author[EntropyOutOfEntropy]{\authorline}
\ifdefined\pdfinfo\pdfinfo{/Author (EntropyOutOfEntropy)}\fi
\date{December 25, 2026}
\begin{abstract}
Let $d(n)$ be the least $m$ for which $x^n=0$ implies $x_1\cdots x_m=0$ in associative algebras over fields of characteristic zero.
We give a Plancherel proof of $d(n)\le n^2-3$ for $n\ge3$. A central sum of transpositions reverses cancellation between two conjugate blocks. Its squared restriction norms exceed the bound imposed by cycle support by a factor $1+3/(n^2-1)$.
We then give an independent computer-assisted proof of $d(n)\le n^2-4$ for $n\ge4$. Exact rational calculations on at most fourteen letters propagate alternation along a cycle, where the Amitsur--Levitzki identity forces vanishing. The appendix contains the complete Python verifier.
\end{abstract}
\maketitle
\section{Introduction}
Throughout, algebras are associative and need not have an identity. The Nagata--Higman theorem \cite{N,H} ensures that $d(n)$ is finite. Kuz'min \cite{K} conjectured equality in his lower bound $n(n+1)/2\le d(n)$. Razmyslov \cite{R} proved $d(n)\le n^2$ and Goel \cite{G} obtained $n^2-2$ for $n\ge3$.
\begin{thm}[Plancherel bound]\label{a} For $n\ge3$, $d(n)\le n^2-3$.\end{thm}
\begin{thm}[Computer-assisted bound]\label{b} For $n\ge4$, $d(n)\le n^2-4$. In particular $d(6)\le32$.\end{thm}
At $n=3$ Theorem~\ref{a} attains Kuz'min's lower bound.

\section{Cycle criterion and restriction}
Identify $\C[S_M]$ with coefficient functions, with counting measure. Write $C_M$ for the span of the $M$-cycles and $I_\lambda$ for the simple ideal indexed by $\lambda\vdash M$. Formanek's criterion \cite{F} in Goel's form \cite[Proposition 2.1 and (F1)]{G} gives, for $M=m+1$ and $m\ge n$,
\begin{equation}\label{crit}
 d(n)\le m\quad\Longleftrightarrow\quad
 C_M\cap\bigoplus_{\substack{\lambda\vdash M\\\lambda\subseteq(n^n)}} I_\lambda=0 .
\end{equation}
The multilinear relations have integer coefficients, so their ranks are unchanged on extending from the rationals to any characteristic-zero field.

Put $H_i=\operatorname{Stab}(i)$ and let $\res_i$ restrict coefficients to $H_i$. Define
\[
 Z_M=\sum_{j<k}(j\,k),\qquad X_i=\sum_{j\ne i}(i\,j),\qquad \sum_iX_i=2Z_M.
\]
Write $L_i,R_i$ for left and right multiplication by $X_i$. In $S^\lambda$, $Z_M$ acts by the sum $z_\lambda$ of the contents (column minus row). Restriction to $H_i$ is multiplicity free, with one summand per removable corner. On this summand $X_i$ acts by the corner content \cite{J,M,OV}.

\begin{lem}\label{off}
For $u\in I_\lambda$ with $\res_i u=0$, only pairs of distinct corner contents occur in the joint $(L_i,R_i)$ decomposition of $u$.
\end{lem}
\begin{proof}
Take a unitary realization $\rho$ of dimension $D$ and put $A=\sum_\sigma u(\sigma)\rho(\sigma)$. If $P_x$ projects onto the summand for content $x$, Fourier inversion gives on $H_i$
\[
 u(\sigma)=\frac{D}{M!}\sum_x\tr(\rho(\sigma^{-1})P_xAP_x).
\]
Independence of matrix coefficients forces each $P_xAP_x=0$. On $P_xAP_y$ the two eigenvalues are $x,y$.
\end{proof}
For a sum of blocks restricting to zero, the same argument kills each diagonal block whose predecessor occurs only once. Multiplication by $Z_M$ preserves these zeros. Thus only shared predecessors contribute to $\res_i Z_M u$. For $u\in C_M$, a transposition splits a cycle into two, counting singletons, so $\res_i Z_M u\in C_{M-1}$.

\section{The two-block Plancherel proof of Theorem A}
Set $N=n^2-2$. The two diagrams in \eqref{crit} are
\[
 \lambda=(n^{n-1},n-2),\qquad \lambda'=(n^{n-2},(n-1)^2).
\]
Their unique common predecessor is $\mu=(n^{n-2},n-1,n-2)$. It is precisely here that the restrictions can cancel.
\begin{lem}
If $a\in I_\lambda$, $b\in I_{\lambda'}$ and $\res_i(a+b)=0$ for every $i$, then for $u=a,b$,
\[
 \sum_i\|\res_i u\|^2=\frac{N+4}{2(N+1)}\|u\|^2 .
\]
\end{lem}
\begin{proof}
Use $D,A$ as in Lemma~\ref{off} for the block of $u$. Put $d=\dim S^\mu$, $p=d/D$, and let $P_i$ project onto the $\mu$-summand. The other summand, with projection $Q_i=I-P_i$, has no partner, so $Q_iAQ_i=0$. Comparing the inversion factors $D/N!$ and $d/(N-1)!$ gives the restricted Fourier matrix $P_iAP_i/(Np)$ on the common summand. Plancherel therefore gives
\[
 \|u\|^2=\frac D{N!}\|A\|_{\HS}^2,\qquad
 \|\res_i u\|^2=\frac D{N!Np}\|P_iAP_i\|_{\HS}^2 .
\]
Here $\|A\|_{\HS}^2=\tr(A^*A)$. Conjugation permutes the projections, so Schur's lemma and traces give $\sum_iP_i=NpI$. Orthogonality of the four matrix blocks gives
\[
 \|P_iAP_i\|_{\HS}^2=\|P_iA\|_{\HS}^2+\|AP_i\|_{\HS}^2-\|A\|_{\HS}^2.
\]
Summing yields the ratio $(2p-1)/p$. Conjugate shapes have equal dimensions, so compute $p$ on $\lambda$. Its corners have contents $1,-2$, the first giving $\mu$. The deleted contents are $0,-1$, hence $z_\lambda=1$. Summing $\rho(X_i)=3P_i-2I$ gives $3Np-2N=2$. Thus
\[
 p=\frac{2(N+1)}{3N},\qquad \frac{2p-1}p=\frac{N+4}{2(N+1)}.\qedhere
\]
\end{proof}
\begin{proof}[Proof of Theorem A]
Let $f=a+b\in C_N$ in the two blocks. Since $z_{\lambda'}=-1$, the element $g=Z_Nf=a-b$ satisfies $\|g\|^2=\|a\|^2+\|b\|^2=\|f\|^2$. On every stabilizer $\res_i g=2\res_i a=-2\res_i b$. The lemma gives
\[
 \sum_i\|\res_i g\|^2=2\sum_i(\|\res_i a\|^2+\|\res_i b\|^2)
 =\left(1+\frac3{N+1}\right)\|g\|^2 .
\]
Yet every permutation in the support of $g$ has two cycles and hence at most one fixed letter since $N>2$. Counting coefficients by fixed letters gives
\[
 \sum_i\|\res_i g\|^2=\sum_{\sigma\in S_N}|\operatorname{Fix}(\sigma)|\,|g(\sigma)|^2\le\|g\|^2 .
\]
The strict excess forces $g=0$, hence $f=0$. Apply \eqref{crit}.
\end{proof}
\section{Three blocks and the proof of Theorem B}
For $n=4,5$ use $d(4)=10$ \cite{VL} and Higman's recursion $d(5)\le2d(4)+1=21$ \cite{H,GE}. Assume $n\ge6$ and reset $N=n^2-3$. Write $[\alpha]$ for the square with the $180^\circ$ rotation of $\alpha$ removed at the lower right, abbreviating $(2,1)$ to $21$, etc. The three blocks in \eqref{crit} are $I_{[3]},I_{[21]},I_{[111]}$. Rotation negates contents, so $z_{[\alpha]}$ equals the content sum of $\alpha$. Adding a box to $\alpha$ removes a corner of opposite content. The predecessors below correspond in order to the listed contents.
\[
\begin{array}{ccrcl}
 M&\lambda&z_\lambda&\text{contents}&\text{predecessors}\\\hline
 N &[3]&3&1,-3 &[31],[4]\\
 &[21]&0&2,0,-2 &[211],[22],[31]\\
 &[111]&-3&3,-1 &[1111],[211]\\
 N-1 &[31]&2&2,0,-3 &[311],[32],[41]\\
 &[211]&-2&3,0,-2 &[2111],[221],[311]\\
 N-2 &[311]&0&3,0,-3 &[3111],[321],[411]
\end{array}
\]
For a fixed anchor $i$ put $L=L_i$, $R=R_i$, $S=L^2+LR+R^2$ and $D=L+R$. The following proposition is proved in the next two sections.
\begin{prop}\label{local}
Let $M\ge2n+12$, $n\ge6$, and let $g\in C_M$ have Fourier support in shapes with at most $n$ rows. Let $h$ be supported on permutations with two cycles, both of length at least two. Suppose for every anchor that
\begin{align}
 (Sg+Dh)(\tau)&=0 &&\text{if $\tau$ has three cycles},\label{three}\\
 (Sh)(\tau)&=0 &&\text{if $\tau$ has four cycles}.\label{four}
\end{align}
Then $g=0$.
\end{prop}
\begin{proof}[Proof of Theorem B assuming Proposition~\ref{local}]
All three sizes are at least $n^2-5\ge2n+12$.

\emph{Single blocks.} For $g\in C_M$ in either $I_{[21]}$ or $I_{[311]}$, the contents are $-q,0,q$ with $q=2$ or $3$. Distinct contents satisfy $x^2+xy+y^2=q^2$. By Lemma~\ref{off}, $Sg=q^2g$. Apply Proposition~\ref{local} with $h=0$.

\emph{The pair.} Let $g=u+v\in C_{N-1}$ in $I_{[31]}\oplus I_{[211]}$. For every $j$, $\res_j Z_{N-1}g$ lies in $C_{N-2}\cap I_{[311]}$, hence vanishes. Thus $h=\tfrac12 Z_{N-1}g=u-v$ has two-cycle support without singletons. Both $u$ and $v$ restrict to zero. Distinct $x,y\in\{2,0,-3\}$ satisfy $x^2+xy+y^2+x+y=6$. Negation reverses the linear term, so
\[
 (S+D-6)u=(S-D-6)v=0,\qquad Sg+Dh=6g,\quad Sh+Dg=6h.
\]
Since $Dg$ has two-cycle support, these imply \eqref{three} and \eqref{four}. Hence $g=0$.

\emph{The original blocks.} Write $f=a+b+c\in C_N$ in the order above. The pair just eliminated contains $\res_i Z_N f$, so $3\res_i a-3\res_i c=0$. The outer predecessor sets are disjoint, hence both restrictions vanish. Lemma~\ref{off} gives $(L_i+R_i)a=-2a$. Summing gives $12a=-2Na$, hence $a=0$. Reversing signs gives $c=0$. The single-block case eliminates $b$, proving \eqref{crit} for $m=n^2-4$.
\end{proof}

\section{Local words and propagation of alternation}
Products act from right to left. For a word $w$ of distinct letters let $(w)$ denote its cycle. Set $G(w)=g((w))$ and $H_B(w)=h((w)(B))$ when all letters are used. Thus $H_B=0$ for singleton $B$, and rotating $B$ preserves $H_B$. Extend evaluations linearly. With $\cy(B)$ the sum of rotations, put
\[
 U(x,B)=x\cy(B)+\cy(B)x,\qquad
 T(x,B,C)=\sum_{\pi\in S_3}W_{\pi(1)}W_{\pi(2)}W_{\pi(3)},
\]
where $(W_1,W_2,W_3)=(x,\cy(B),\cy(C))$. Suppress common contexts $P,Q$, so $G(T)$ means $G(PTQ)$, and similarly for $H$.
\begin{lem}
For disjoint letters forming the indicated words with $B,C,E$ nonempty,
\begin{align}
 G(T(x,B,C))+H_C(U(x,B))+H_B(U(x,C))&=0,\label{word1}\\
 H_E(T(x,B,C))+H_C(T(x,B,E))+H_B(T(x,C,E))&=0.\label{word2}
\end{align}
\end{lem}
\begin{proof}
Evaluate \eqref{three} at $(PxQ)(B)(C)$ with anchor $x$. Both transpositions must join cycles to reach a long cycle. Left multiplication by $(x\,y)$ for $y$ in $B$ inserts the rotation starting at $y$ before $x$. Right multiplication inserts the rotation starting at its successor after $x$. Each rotation occurs once. Thus $L^2,R^2,LR$ insert both blocks before, both after, or one on either side, respectively, in all six orders. In $Dh$ one block remains untouched. This gives \eqref{word1}. At $(PxQ)(B)(C)(E)$ in \eqref{four}, two joins leave one of three blocks untouched, giving \eqref{word2}.
\end{proof}
Let $W_7$ consist of functions on orderings of seven labels admitting auxiliary functions $H_B$ on the remaining labels for $|B|=2,3$, invariant under rotation of $B$, satisfying \eqref{word1}--\eqref{word2} in every internal context with auxiliary lengths $1,2,3$ and the singleton convention. Fixing the same external context for all terms shows that $G$ belongs locally to $W_7$.
For $m>7$, impose $W_7$ on every consecutive seven positions to define $W_m$. Depth now refers to the Fourier support on \emph{positions} of a word, with $\dep(\lambda)=m-\ell(\lambda)$ for $\lambda\vdash m$. This differs from Fourier support of $g$ on permutations.
\begin{lem}[Finite calculation]\label{finite}
In $W_7$, alternation on positions $1$ through $4$ implies alternation on positions $1$ through $5$. Every function in $W_{14}$ has depth at most three.
\end{lem}
Section~\ref{calc} proves both assertions.
\begin{lem}\label{al}
The signed sum of $G$ over reorderings of any $2n$ consecutive positions vanishes.
\end{lem}
\begin{proof}
Let $P_\sigma$ send tensor factor $j$ to slot $\sigma(j)$ on $(\C^n)^{\otimes M}$. Schur--Weyl duality \cite{E} supplies every shape with at most $n$ rows. By Fourier inversion and self-duality, $g(\sigma)$ is a linear functional of $P_\sigma$. For arbitrary endomorphisms $A_j$, contraction gives
\[
 \tr((A_1\otimes\cdots\otimes A_M)P_{(w_1\cdots w_M)})
 =\tr(A_{w_M}\cdots A_{w_1}).
\]
The consecutive factors in the signed sum give, up to sign, the standard polynomial of degree $2n$, zero by Amitsur--Levitzki \cite{AL}. Elementary tensors span the endomorphism algebra and the trace pairing is nondegenerate.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{local}]
Suppose every interval of length $t+4$ has depth at most $d$, with $(t,d)$ successively $(10,3),(6,2),(2,1)$. Project the first $t$ positions onto depth $d$ using the central idempotents of $S_t$. Greater depths are absent since depth never decreases along a branching path. To retain depth $d$, all four added boxes must start new rows. They are consecutive in the first column, so adjacent swaps on these positions act by $-1$.

The projection combines permutations of the first $t$ positions and preserves every seven-position condition in the complement. Starting at $t+1$, slide Lemma~\ref{finite} one place at a time. Alternation extends through $M-2$, giving $M-t-2\ge2n$ consecutive alternating positions. Lemma~\ref{al} applies termwise to the projection. Its signed sum is also $(2n)!$ times the projected value, forcing that value to vanish.

Rotate the cyclic word to obtain the conclusion on every interval. Lemma~\ref{finite} starts the descent
\[
 (14,3)\longrightarrow(10,2)\longrightarrow(6,1)\longrightarrow(2,0).
\]
Every adjacent swap now acts negatively. Lemma~\ref{al} gives $G=0$ and hence $g=0$.
\end{proof}
\section{Exact rational verification}\label{calc}
\begin{proof}[Proof of Lemma~\ref{finite}]
All kernels and images below commute with extension from $\mathbb Q$ to $\C$. An ordering $p$ maps positions to labels. In a Specht representation $\rho$ write coefficients as $u^*\rho(p)v$. A reordering $w$ replaces $p$ by $pw$, hence $v$ by $\rho(w)v$. Each equation holds under all relabelings, so independence of matrix coefficients lets us solve for each column with the row index free.

\emph{Coordinates.} Order standard tableaux recursively by the last corner. For adjacent swap $s_i$ put $a=1/(c_T(i+1)-c_T(i))$, where $c_T(j)$ is the content occupied by $j$. The rational seminormal form \cite{M,OV} is
\[
 \rho(s_i)v_T=av_T+(1-a)v_{s_iT},
\]
omitting the second term for a nonstandard tableau. The code indexes positions from zero.

\emph{Seven letters.} For each $\lambda\vdash7$ encode $G,H_B$ by columns $v_0,v_2,v_3$, listing the $c=|B|$ auxiliary letters first. Impose $\rho((1\,\cdots\,c))v_c=v_c$ for $c=2,3$. In each equation sum $\rho(w)v_c$ over its terms and impose zero.
The function \texttt{equations} takes two or three sorted auxiliary lengths between one and three of total $s\le6$. Use one anchor and split the $6-s$ remaining context letters in every possible way. For two lists include the $G$ term. In either case keep each nonsingleton list in turn untouched and sum over all orders and inserted rotations of the remaining blocks including the anchor. Discard the empty three-singleton equation. This yields 27 equations with 580 terms counted with multiplicity.
The function \texttt{seven} projects the joint kernel onto $v_0$ and retains independent columns $A_\lambda$. With $s_i$ now denoting its matrix, it verifies
\[
 (I+s_4)A_\lambda\ker
 \begin{pmatrix}(I+s_1)A_\lambda\\(I+s_2)A_\lambda\\(I+s_3)A_\lambda\end{pmatrix}=0
\]
for every shape, proving the first assertion.

\emph{Longer intervals.} For $8\le m\le14$ let $B=\bigoplus_{\mu\nearrow\lambda}A_\mu$ in branching order. Its image imposes the prefix condition by restriction to $S_{m-1}$, with each last label fixed in turn. The free row index tests every row in each block. Put $P=\rho((1\,2\,\cdots\,m))$. Moving the last position to the front replaces $v$ by $P^{-1}v$, so the suffix condition requires $v\in P\im B$. Every seven-position interval lies in the prefix or suffix. Hence \texttt{extend} computes
\[
 \im A_\lambda=\im B\cap\im(PB)
\]
by mapping a basis of $\ker[B\ {-PB}]$ to $Bx$ for pairs $(x,y)$. This map is injective since both matrices have full column rank.
The nonzero multiplicities at the endpoints are
\[
\begin{array}{lrrr}
\lambda&\dep& m=7&m=14\\\hline
(1^m)&0&1&1\\
(2,1^{m-2})&1&5&5\\
(2^2,1^{m-4})&2&7&7\\
(3,1^{m-3})&2&6&9\\
(2^3,1^{m-6})&3&1&1\\
(3,2,1^{m-5})&3&2&3\\
(4,1^{m-4})&3&1&2
\end{array}
\]
For $m=7,\ldots,14$ the dimensions $\sum_\lambda(\dim S^\lambda)\operatorname{rank}A_\lambda$ are respectively
\[
 323,\quad548,\quad983,\quad1408,\quad1851,\quad2373,\quad3045,\quad3832.
\]
At length fourteen every surviving shape has at least eleven rows, proving the second assertion.
\end{proof}
\section{Lean}
\textbf{Theorem~\ref{a} has been formalized in Lean.}
This establishes $d(n)\le n^2-3$ for $n\ge3$.
The formalization has passed
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51879776250}{Palomar's automated checks (GitHub Actions run 51879776250)}.
Palomar's review is pending.

For Theorem~\ref{b}, the bound $d(n)\le n^2-4$ for $n\ge4$,
the proof requires checking a large number of exact rational certificates
(Section~\ref{calc}). At present we cannot complete this formalization
without relying on Lean's \texttt{native\_decide} tactic.

\subsection*{Disclosure}
This research was prepared with assistance from OpenAI's Codex and ChatGPT. The finite verification uses exact arithmetic. The paper has not undergone peer review.

\clearpage\appendix
\section{Complete Python verifier}
Save the listing as \texttt{verify\_n2\_4.py} and run \texttt{python verify\_n2\_4.py} with Python 3.10 or later and SymPy 1.14. The listing is self-contained.
\begin{lstlisting}[basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true,showstringspaces=false,numbers=left,numberstyle=\tiny,numbersep=9pt,breaklines=true]
"""Small exact verifier for the two finite assertions in the paper.

Run with Python 3.10+ and SymPy 1.14.  No random or floating-point tests.
Positions in the code start at 0.  A permutation lists the original
letters in the order in which they are to occur.
"""
from functools import cache
from itertools import combinations_with_replacement, permutations, product
from sympy import Rational, SparseMatrix, Matrix, eye, zeros


def partitions(m, bound=None):
    if m == 0:
        yield ()
        return
    for j in range(1, min(bound or m, m) + 1):
        for rest in partitions(m-j, j):
            yield (j,) + rest


def parents(shape):
    """Predecessor shape and content of deleted box, in branching order."""
    for row, width in enumerate(shape):
        if row+1 == len(shape) or width > shape[row+1]:
            shortened = (width-1,) if width > 1 else ()
            yield shape[:row] + shortened + shape[row+1:], width-row-1


@cache
def contents(shape):
    if not shape:
        return [()]
    return [t+(x,) for q,x in parents(shape) for t in contents(q)]


class Specht:
    def __init__(self, shape):
        self.tabs = contents(shape)
        self.d = len(self.tabs)
        self.index = {t:i for i,t in enumerate(self.tabs)}
        self.generators = {}

    def swap(self, i):
        """Rational seminormal form for the swap of i and i+1."""
        if i not in self.generators:
            entries = {}
            for col,t in enumerate(self.tabs):
                a = Rational(1, t[i+1]-t[i])
                entries[col,col] = a
                u = t[:i]+(t[i+1],t[i])+t[i+2:]
                if u in self.index:
                    entries[self.index[u],col] = 1-a
            self.generators[i] = SparseMatrix(self.d, self.d, entries)
        return self.generators[i]

    def act(self, word, X):
        # Sort by right swaps. The first swap in sorting is the
        # rightmost factor of the permutation, so acts on X first.
        w = list(word)
        for i in range(len(w)):
            j = w.index(i)
            while j > i:
                w[j-1],w[j] = w[j],w[j-1]
                X = self.swap(j-1)*X
                j -= 1
        return X


def kernel(A):
    cols = A.nullspace()
    return Matrix.hstack(*cols) if cols else zeros(A.cols, 0)


def rotations(w):
    return [w[i:]+w[:i] for i in range(len(w))]


def equations():
    """All local equations on seven letters, up to relabeling.
    A term (c,w) uses component c with its c auxiliary letters first.
    The anchor is 0. Spare letters are left and right context.
    """
    for r in (2,3):
        for sizes in combinations_with_replacement((1,2,3), r):
            if sum(sizes)>6:
                continue
            blocks = [(0,)]
            j = 1
            for size in sizes:
                blocks.append(tuple(range(j,j+size)))
                j += size
            for split in range(j,8):
                left, right = tuple(range(j,split)), tuple(range(split,7))
                terms = []
                # Drop no block for G, or keep one block as auxiliary.
                options = [()] if r == 2 else []
                options += [b for b in blocks if len(b)>1]
                for aux in options:
                    rest = [b for b in blocks if b != aux]
                    for order in permutations(rest):
                        for pieces in product(*(rotations(b) for b in order)):
                            word = aux + left + sum(pieces,()) + right
                            terms.append((len(aux),word))
                if terms:
                    yield terms


def seven(shape, eqs):
    S = Specht(shape)
    I = eye(S.d)
    # Each component is a column matrix on the same parameter space.
    # Require auxiliary cyclic invariance first.
    J = {0:I}
    for c in (2,3):
        p = tuple(range(1,c))+(0,)+tuple(range(c,7))
        J[c] = kernel(S.act(p,I)-I)
    A = Matrix.diag(*J.values())
    V = {c:A[i*S.d:(i+1)*S.d,:] for i,c in enumerate(J)}
    for terms in eqs:
        R = sum((S.act(w,V[c]) for c,w in terms),zeros(S.d,V[0].cols))
        B = kernel(R)
        V = {c:U*B for c,U in V.items()}
        if B.cols == 0:
            break
    # Project onto G and retain independent columns.
    G = V[0][:,list(V[0].rref()[1])]
    W = G*kernel(Matrix.vstack(*[(I+S.swap(i))*G for i in range(3)]))
    if not ((I+S.swap(3))*W).is_zero_matrix:
        raise ArithmeticError(("alternation failed",shape))
    return G


def extend(shape, old):
    """Prefix and suffix intersection. The cyclic shift is s0 ... s(m-2)."""
    blocks = [old[q] for q,x in parents(shape)]
    if not any(B.cols for B in blocks):
        return zeros(sum(B.rows for B in blocks),0)
    S = Specht(shape)
    A = SparseMatrix.diag(*blocks)
    B = A
    for i in range(sum(shape)-2,-1,-1):
        B = S.swap(i)*B
    C = kernel(A.row_join(-B))
    return A*C[:A.cols,:]


def main():
    eqs = list(equations())
    print("Number of seven-letter equations up to relabeling:",len(eqs))
    old = {}
    for m in range(7,15):
        new = {}
        for p in partitions(m):
            new[p] = seven(p,eqs) if m == 7 else extend(p,old)
        old = new
        mult = {p:V.cols for p,V in old.items() if V.cols}
        depth = max(m-len(p) for p in mult)
        dim = sum(V.rows*V.cols for V in old.values())
        print("length",m,"dimension",dim,"depth",depth,flush=True)
        if m in (7,14):
            for p,k in mult.items():
                print(" ",p,":",k,flush=True)
    if depth > 3:
        raise ArithmeticError("depth at 14 exceeds 3")
    print("PASS. Alternation extends from 4 to 5 at length 7.")
    print("PASS. Every shape at length 14 has at least 11 rows.")


if __name__ == "__main__":
    main()

\end{lstlisting}
\end{document}